\documentclass[10pt,a4paper]{amsart}
\ifdefined\pdfmapfile
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+euler.map}
\pdfmapfile{+latxfont.map}
\pdfmapfile{+lm.map}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=54pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\Z}{\mathbf Z}
\newcommand{\OO}{\mathcal O}

\DeclareMathOperator{\ord}{ord}

\title[Polynomial evaluation on character grids]{Polynomial evaluation on character grids: section ranks and a height obstruction}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\hypersetup{pdftitle={Polynomial evaluation on character grids: section ranks and a height obstruction},pdfauthor={Lucas Duchet-Annez}}
\begin{document}
\begin{abstract}
A single multiplicative grid gives two orders of projected polynomial
evaluation for every compactly supported step profile of constant weight.
We identify their common maximal limiting space and compute its rank
by the geometric slope transform. At a fixed prime the same evaluations
have a nonzero limiting index for adjacent bands and satisfy a projected
divisibility estimate. After any algebraic specialization of the common
scale, the section ranks are unchanged but the Euclidean slope transform
vanishes at every fixed tilt for positive-area profiles. A height bound
uniform in the scale explains this separation.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

A polynomial evaluation table has several different invariants: the
generic rank, the integral image at a finite place, and the degree
computed with a metric. The first two need not determine the third.
We give a family in which all three can be compared on the same tables.
In particular, two independently imposed orders of projected evaluation
select the same polynomial subspace in the limit. The limit agrees
with the geometric slope transform over a rational function field,
but not with its number-field counterpart for the usual coefficient
metrics.

The two-order question is motivated by the thin tests and rank identity
in \cite[\S 10, especially (10.9)--(10.13)]{RH}. We use a constant
weight and a fixed finite prime. We do not use that manuscript's
global theorems or assert that our grids satisfy its hypotheses.
Classical polynomial interpolation and its integral variants
(see, for example, \cite{Bhargava}) supply the finite algebra. The
specific feature here is that one grid simultaneously supports a
moving two-order comparison, a positive local index in the limit,
and a specialization with a provably different slope transform.

\section{The grid and the geometric slope transform}
\label{sec:grid}

Fix an odd prime \(p\), and write \(\ell=\log p\). Let \(L,K\to
\infty\), with \(p\nmid L\) and \(K\) even. At every mesh put
\[
 N=\left\lfloor LK/\ell+\tfrac12\right\rfloor,\qquad
 \pi=p^{1/K},\qquad A^L=1+\pi,\qquad B=1+\pi^2 .
\]
Here \(\pi>0\) in one complex embedding. Choose a place over \(p\)
and the root \(A\) with primitive \(L\)-th root reduction: start with
an unramified local field containing the residue roots, adjoin
\(\pi\), and apply simple-root lifting. In that local field \(\pi\)
is a uniformizer. We work over a number field \(k\) containing these
algebraic numbers, with the chosen place.

For \(a=(i,j)\in\Z^2\) write
\[
 c_a=A^iB^j,\qquad t_i=i\ell/L,\qquad h_j=j/K .
\]
The \(c_a\) are distinct. A relation raised to the \(L\)-th power
would give \((1+\pi)^i(1+\pi^2)^{Lj}=1\). Comparing absolute values
in the real embeddings with \(\pi\) and \(-\pi\) gives \(i=0\),
since \(1+\pi>\lvert1-\pi\rvert\); then \(j=0\). The embeddings
exist by Eisenstein and the parity of \(K\). Also \(c_{a+b}=c_ac_b\).

A profile \(P\) is a bounded nonnegative step function on \(\R\)
with compact support and finitely many steps. Let
\[
 I(P)=\{(i,j): |h_j|<P(t_i)/2\},\qquad
 \mu(P)=\int_{\R} P(t)\,dt,\qquad m=\# I(P).
\]
We fix endpoint conventions; changing them has no effect on the
limits. Rectangle counting gives
\begin{equation}
 \label{eq:counts}
 \frac{m}{N}=\mu(P)+O_P(L^{-1}+K^{-1}),\qquad
 \frac{\#(I(P)\mathbin{\triangle}(I(P)+(r,0)))}{N}
       =O_P(|r|/L+L^{-1}+K^{-1}).
\end{equation}
The same bound with \(|r|\ell/L\) replaced by \(|s|\) holds
for a real translate \(P(t-s)\). Indeed only columns near
the finitely many endpoints can change, and the number of vertical
points in a column is bounded by \(K\|P\|_\infty+1\). Comparison
between real translation and translation by a nearest mesh step
thus costs \(O_P(L^{-1}+K^{-1})\) in normalized row count, uniformly
in the translation.

Let \(T\) be indeterminate and use the standard polynomial coefficient
bundle on \(\mathbf P^1_{k,T}\). At width \(W\), evaluation at
\(Tc_a\) for \(a\in I(P)\) has kernel
\begin{equation}
 \label{eq:ker}
 \mathcal K_W(P)= f_P k(T)[Z]_{<W-m},\qquad
 f_P(Z)=\prod_{a\in I(P)}(Z-Tc_a).
\end{equation}
A nonpositive degree bound denotes the zero space. Monic division
gives the same kernel on the integral polynomial lattice.
We measure geometric degrees over the marked parameter \(U=T^N\),
dividing degree on \(\mathbf P^1_{k,T}\) by \([k(T):k(U)]=N\);
we then normalize both degree and rank by \(N\).
Thus, for a rational plane \(E\), let \(d(E)\) be the degree
of its saturated subbundle divided by \(N^2\), and set
\[
 H_W(P;v)=\sup_{E\subseteq\mathcal K_W(P)}
             \bigl(d(E)+v\dim(E)/N\bigr).
\]

\begin{prop}\label{prop:geom}
Writing \(u=m/N\), one has
\[
 -d(\mathcal K_W(P))=(W/N-u)_+u,
 \qquad H_W(P;v)=(W/N-u)_+(v-u)_+ .
\]
\end{prop}
\begin{proof}
For \(W>m\), homogenized multiplication by \(f_P\) defines
\(\OO(-m)^{W-m}\to\OO^W\). At a finite point it has full
rank by monicity; at infinity it has full rank because the
coefficient of \(Z^0 T^m\) is nonzero and the other coefficients
have smaller \(T\)-degree. It is therefore a subbundle and is the
saturation of \eqref{eq:ker}. A rank-\(s\) subbundle of it has
degree at most \(-ms\), as the determinant maps nontrivially to
a sum of copies of \(\OO(-ms)\). The full kernel has degree
\(-m(W-m)\). Dividing by \(N^2\) bounds the objective, and the
zero space or the full kernel attains it. The case \(W\le m\)
is immediate.
\end{proof}

\section{Projected tests in the two orders}
\label{sec:tests}

Use polynomials of \(Y\)-degree \(<W\) and \(X\)-degree \(<V\),
with \(W/N\to w\), \(V/N\to v\). A probe \(Q\) at \(s\) is
a step profile supported in \([s-\delta,s+\delta]\), of positive
mass and height at most \(\delta\). In the first order the test
evaluates at \(X=Tc_b\) for \(b\in I(Q)\) and at
\(Y=Tc_d\) for \(d\in I(P(\cdot-s))\). In the reverse order first
evaluate \(Y=Tc_b\) and use \(X=Tc_d\) with the reflected profile
\(P(s-\cdot)\). A sequence of spaces passes if the image rank,
divided by \(N^2\) and then by \(\mu(Q)\), has mesh limsup bounded
by a function of \(\delta\) tending to zero, uniformly in the
centers and fixed probes. The probe is fixed before the mesh limit.
For subspaces \(E,D\) in a mesh, the directed rank distance
from \(E\) to \(D\) is \(\dim(E/(E\cap D))/N^2\).

\begin{thm}\label{thm:cuts}
In each order the same sequence of spaces passes and contains
every passing sequence up to directed rank distance tending to zero:
\begin{equation}
 \label{eq:diagonal}
 D_N(P)=\left(\prod_{a\in I(P)}(Y-c_aX)\right)
        k(T)[Y,X]_{\deg_Y<W-m,\ \deg_X<V-m}.
\end{equation}
Its normalized rank is \(H_W(P;V/N)\), tending to
\((w-\mu(P))_+(v-\mu(P))_+\).
Maxima of profiles correspond to intersections.
\end{thm}
\begin{proof}
For a base node \(b\) replace the frozen opposite targets in the first
order by \(a+b\) with \(a\in I(P)\). In the second order use \(-a+b\).
The resulting points in both orders lie on the lines \(Y=c_a X\).
Since \(|t_{b_1}-s|\le\delta\), where \(b_1\) is the first coordinate
of \(b\), the row replacement costs at most
\(O_P(N(\delta+L^{-1}+K^{-1}))\) per base node by \eqref{eq:counts}.
The vertical coordinate also shifts, by at most \(\delta/2\);
at each column this changes a bounded interval of vertical indices
by \(O(K\delta+1)\). This contributes the same order of error.
The normalized loss is consequently \(O_P(\mu(Q)\delta)\)
in the mesh limit. Thus \eqref{eq:diagonal} passes.

For the converse, fix a mass \(M>w+v+1\). For each fixed \(\delta>0\)
choose a finite disjoint list of rectangular probes of widths and
heights \(\delta\), with total mass between \(M\) and
\(M+2\delta^2\). The unbounded horizontal axis permits this.
Eventually the list supplies more than \(W+V\) distinct base nodes.
A passing sequence has image rank at most
\(N^2 O_{P,M}(\delta+\varepsilon(\delta))+o(N^2)\) in the combined
moving tests, by subadditivity of rank and the row replacement bound.
Here \(\varepsilon(\delta)\to0\) bounds the frozen tests.
In the exact common kernel for these moving tests,
\(F(c_aX,X)\) vanishes at more than \(W+V\) distinct \(X\)-values
and has degree at most \(W+V-2\), so is zero identically.
In the reverse order use \(F(Y,c_a^{-1}Y)\) instead.
Each linear factor divides \(F\); unique factorization gives their
product. Degrees in each variable are additive under multiplication,
so this kernel is precisely \eqref{eq:diagonal}.
Taking the mesh limsup and then \(\delta\to0\) proves maximality.
The formula for the rank follows from Proposition~\ref{prop:geom}.
The relation for maxima follows from the union of the factor sets.
\end{proof}

\section{A local index and a projection estimate}
\label{sec:local}

Use the Gauss valuation above \(p\) with \(T\) a unit of
transcendental residue. Normalize \(\ord_p(\pi)=1/K\).
Consider two intervals of length less than \(\ell\), the second
a translate of the first by \(\ell\). For profiles \(P,Q\)
supported respectively in these intervals, let \(r_i,s_i\) be
the sample counts of their columns at \(i,i+L\).
Different first indices modulo \(L\) give different residue centers.
Within one column all differences have valuation at least \(2/K\);
between its paired columns the valuation is exactly \(1/K\) since
\[
 (1+\pi)(1+\pi^2)^{j'-j}-1\equiv\pi\pmod{\pi^2}.
\]
These statements hold for negative indices because the bases are units.

\begin{prop}\label{prop:index}
For \(W\) at least the number of nodes of the union, the normalized
log index of the joint image in the product of the separate
images, at the chosen place, is
\[
 \frac{\log p}{KN}\sum_i r_i s_i
   \ \longrightarrow\ (\log p)\int P(t)Q(t+\ell)\,dt .
\]
Here each unit of uniformizer length contributes \((\log p)/K\)
before dividing by \(N\).
\end{prop}
\begin{proof}
For any integral node set, division by its monic node polynomial
shows that the evaluation image for sufficiently large width is
the image of the square Vandermonde matrix. Taking the ratio of
the joint determinant and the separate determinants leaves precisely
the cross differences. Only the paired columns contribute to the
valuation. The limit follows by rectangle counting since
\(r_i=KP(t_i)+O(1)\), \(s_i=KQ(t_i+\ell)+O(1)\), and
\(N\sim LK/\ell\).
\end{proof}

\begin{lem}\label{lem:projection}
Let two groups of \(r,s\) nodes be in one residue disc over a
discrete valuation ring with uniformizer \(\pi\).
Assume their cross differences have uniformizer order exactly one.
In the polynomial coefficient lattice, reduce the two monic
vanishing submodules modulo \(\pi^D\), where \(D\ge r+s\), and
intersect the reductions. Modulo \(\pi^b\), for \(0<b\le D\), this
intersection lies in the reduced monic vanishing submodule on
any \(d\le r+s-b\) nodes in the disc. If \(b>r+s\) no
conditions are asserted.
\end{lem}
\begin{proof}
Choose a lift \(c\) of the residue center and substitute
\(Z=c+\pi X\). Rescale the two monic node polynomials by
\(\pi^{-r}\) and \(\pi^{-s}\). Their reductions have disjoint
root sets, hence are comaximal modulo \(\pi^D\). The substituted
polynomial of a member of the intersection is divisible by both,
hence by their product. Modulo \(\pi^{r+s}\) its degree is
less than \(r+s\), because its degree-\(j\) coefficient is divisible
by \(\pi^j\). Monic division then shows that the whole substituted
polynomial is zero modulo \(\pi^{r+s}\).
For the desired node polynomial of degree \(d\), the rescaled
monic division has zero remainder modulo \(\pi^{r+s}\).
Returning to \(Z-c\), its remainder coefficients of degree
\(j<d\) are divisible by \(\pi^{r+s-j}\), hence by \(\pi^b\).
A remainder of zero after reduction gives membership in the
reduced vanishing submodule, also in bounded degree, by monic
division. Estimates on distinct residue discs combine because
their monic node polynomials are comaximal.
\end{proof}

\section{Specialization and arithmetic degree}
\label{sec:height}

For the arithmetic degree convention see \cite[\S 1]{BC}. Over a
number field, use the standard Euclidean coefficient norm at
infinity and the coefficient maximum norm at finite places,
with absolute field-degree weights. Write \(\widehat\deg E\)
for the degree of the saturated subspace with these metrics,
before rank normalization, and \(h\) for absolute logarithmic
Weil height.

\begin{lem}\label{lem:height}
Let \(a_1,\ldots,a_m\) be algebraic numbers and put
\(f(Z)=\prod_{i=1}^m(Z-a_i)\). For every rank-\(s\) subspace
\(E\) of the bounded-degree polynomials divisible by \(f\),
\[
 -\widehat\deg E\ge s\sum_{i=1}^m h(a_i).
\]
\end{lem}
\begin{proof}
Choose a basis of the multiplier space with distinct increasing
degrees by elimination, and let \(\Delta\ne0\) be the corresponding
pivot minor, the product of the leading coefficients.
At a finite place the exterior norm of its multiplied basis
is the original exterior norm times \(\|f\|_{\mathrm{Gauss}}^s\):
after dividing \(f\) by a coefficient of maximal norm,
multiplication is injective on the residue polynomial ring, so it
takes a primitive integral basis to one with independent reductions.
The original norm is at least \(|\Delta|\), and Gauss
multiplicativity gives \(\|f\|_{\mathrm{Gauss}}=\prod_i\max(1,|a_i|)\).

At an infinite place apply Gram--Schmidt to the multiplied
basis in order of increasing degree. Each residual is still
divisible by \(f\) and keeps its leading coefficient. Its
coefficient norm equals the circle \(L^2\) norm, bounded below
by its geometric mean there. Jensen's formula bounds that mean
below by the modulus of its leading coefficient times
\(\prod_i\max(1,|a_i|)\), since it contains the indicated roots.
Multiplying the bounds gives the same inequality for the exterior
norm as at the finite places. Summing logarithms over all places
cancels the contribution of the single algebraic number
\(\Delta\) by the product formula. This proves the assertion.
\end{proof}

\begin{thm}\label{thm:failure}
At each mesh replace \(T\) by an arbitrary nonzero algebraic
number \(\tau\), allowed to vary with the mesh. The largest
limiting projected-test ranks of Theorem~\ref{thm:cuts} do not
change. But for every profile \(P\) of positive area the
arithmetic transform
\[
 \sup_{E\subseteq\mathcal K_W(P)_\tau}
   \left(\frac{\widehat\deg E}{N}+ v\frac{\dim E}{N}\right)
\]
is eventually zero at each fixed finite tilt \(v\), uniformly
in \(\tau\). In particular, if \(w,v>\mu(P)\), the arithmetic
transform is strictly smaller than the limiting projected-test rank.
\end{thm}
\begin{proof}
The rank argument used only distinctness of the nodes, multiplication
of the characters, and a common nonzero scale; it works verbatim.
For the height lower bound, a \(j,-j\) pair in one column satisfies
\[
 h(\tau A^i B^j)+h(\tau A^i B^{-j})\ \ge\ h(B^{2j})=2j h(B).
\]
Also
\[
 h(B)\ge K^{-1}\log
 \left|\operatorname{Norm}_{\Q(\pi)/\Q}(1+\pi^2)\right|
 =\frac{2}{K}\log|1-(-1)^{K/2}p|
 \ge\frac{2\log(p-1)}K .
\]
For the equality, the images of \(\pi^2\) are the roots of
\(X^{K/2}-p\), each counted twice. The height bound follows
by bounding the archimedean sum of logarithms below by the
logarithm of the norm. Any positive-area step profile has a
positive-length interval of height bounded below; hence there
are \(\gg_P L\) columns with pairs for \(1\le j\le c_PK\).
Summing over these pairs shows that \(\sum h(\tau c_a)\gg_{P,p} LK\),
independently of \(\tau\). Lemma~\ref{lem:height} now makes the
objective negative on every nonzero subspace for sufficiently
fine meshes. The zero space attains zero.
\end{proof}

If \(\tau\) is a unit at the chosen place above \(p\), the local
index and projection proof are also unchanged, using flat base
extension and powers of the same \(\pi\). Thus the discrepancy
can persist even when the local data, and not only the generic ranks,
are retained.

\newpage
\section{A two-band incompatibility}

There is also a numerical obstruction that does not specify the
arithmetic metric. Suppose a degree rule retains the rank formula
of Theorem~\ref{thm:cuts} and recovers the kernel cost by taking
\(\lim_{v\to\infty}((w-\mu(P))v-H_W(P;v))\) in the limiting
model. It must give \(h_w(P)=(w-\mu(P))\mu(P)\) for
\(w>\mu(P)\). Suppose further that the added slot has the affine
cost \(w\mu(Q)+\lim_{z\to\infty}(h_z(Q)-z\mu(Q))\), and that
adding a disjoint paired band subtracts at least the index of
Proposition~\ref{prop:index}. These are constant-weight analogues
of the additional degree rules in \cite[(9.33), (9.42), (10.45)]{RH};
the assumptions here are stated separately.

For two unit-height intervals of length \(l\) at distance
\(\ell\) by translation, these rules give
\[
 2l(w-2l)\le 2l(w-l)-l\log p\qquad(w>2l).
\]
This is impossible for \(0<2l<\log p\).
Thus even an alternative metric cannot keep the full rank formula
and implement that degree saving with those recovery rules.
Neither this implication nor the specialization result rules out
a model with different ranks, metrics and recovery rules.
In particular the arguments make no claim about a common
arithmetic system across varying primes.

\medskip
\noindent\textbf{Methodology.}
OpenAI ChatGPT assisted in proof checking and drafting. The
results in this note have direct proofs and do not depend on
computer verification.

\end{document}